\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,booktabs,microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage{xcolor}
\definecolor{link}{RGB}{16,72,100}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,pdfauthor={David Ganz},
pdftitle={Four prescribed values of a nonexpansive map}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Fix}{\operatorname{Fix}}

\newcommand{\B}{\mathcal B}
\newcommand{\Q}{\{0,1\}}

\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\lcm}{lcm}
\allowdisplaybreaks[1]
\title{Four prescribed values of a nonexpansive map}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
When do four prescribed values extend to a nonexpansive map between Hamming cubes?
The six pair distances and the minimum sum of distances to a center must each weakly decrease.
If the two center costs agree, all six distance losses must also be even.
We prove that these conditions suffice.
The extension has a linear-size circuit without copying. We determine the minimum number of three-input gates among circuits of input arity at most three.
The criterion holds on finite median graphs as well.
For three parties and a purifier it determines which integer presentations of a valid graph cut inequality admit a contraction on the full cube at the original scale and which require an even multiple.

For real $L^1$ spaces the optimal Lipschitz constant is the maximum of the seven corresponding ratios. For any finite number of prescribed values we give a finite corner test and two explicit interpolation formulas. A nine-point example shows why the seven ratios need not suffice on an arbitrary metric host.
For a fixed four-point metric, the sharp extension factor over all host spaces and real $L^1$ targets is the minimum length of a star centered at a label divided by the maximum length of a perfect matching.
Its worst value is $3/2$.
We also construct arbitrarily large minimally infeasible prescriptions and characterize fixed sets of one or several nonexpansive maps on a prescribed finite median graph.
\end{abstract}

\section{The extension problem}

Write $Q_n=\Q^n$ with Hamming distance, allowing $Q_0$.
A map is \emph{nonexpansive} if it is $1$-Lipschitz.
For a list $x=(x_1,x_2,x_3,x_4)$ in a metric space $X$ put
\[
 D_{ij}(x)=d_X(x_i,x_j),\qquad
 C_X(x)=\inf_{z\in X}\sum_{i=1}^4 d_X(x_i,z).
\]
We abbreviate the latter to $C(x)$ when the space is clear.
The ambient space matters. Two isometric lists can have different costs.
Repeated points are allowed throughout the prescription problem.

\begin{theorem}[Four prescriptions]\label{th:main}
Let $x$ be a list in $Q_n$ and $y$ a list in $Q_m$. Write
\[
 s_{ij}=D_{ij}(x)-D_{ij}(y),\qquad t=C(x)-C(y).
\]
A nonexpansive map $F:Q_n\to Q_m$ with $F(x_i)=y_i$ for all $i$ exists if and only if
\begin{equation}\label{eq:test}
 s_{ij}\geq 0\quad(i<j),\qquad t\geq0,\qquad
 t=0\ \Longrightarrow\ s_{ij}\in 2\mathbb Z\quad(i<j).
\end{equation}
Such a map can then be built with $O(n+m+1)$ gates from a fixed finite collection of nonexpansive gates having at most three inputs and four outputs, with constants, wire permutations and no copying of data wires.
The same existence criterion holds between any two finite median graphs with their graph metrics.
\end{theorem}

Gregor \cite[Problem 1, p.~7-3]{Gregor7} records the cube question as a problem of Feder \cite{FederBook}.
It asks for necessary and sufficient conditions on four pairs. With three pairs, the pairwise conditions alone suffice.
Indeed, repeat the third pair. Then the cost is $D_{13}+D_{23}$ and in case of equality the remaining loss is even by bipartiteness, so Theorem~\ref{th:main} applies.

\begin{example}[Two obstructions]\label{ex:square}
Take $x_1,\ldots,x_4$ to be the unit vectors in $Q_4$. Their pair distances are two and $C(x)=4$.
If $y$ consists of the even words in $Q_3$, the pair distances are still two, but each coordinate contributes two to the minimum total distance, giving $C(y)=6$.
If $y$ consists of the corners of $Q_2$, then $C(y)=4$ and the four adjacent pairs have loss one.
In fact the image of the origin would have to lie within one step of all four corners.

The second example is known in the literature on holographic entropy inequalities. Complementing the last input bit gives precisely the boundary data of Grimaldi, Headrick, Hubeny and Shteyner \cite[(3.1)--(3.4)]{GHHS}, up to ordering. Hippel\"ainen \cite[(6.12)]{Hipp} gives the example and its even scaling spectrum.
Theorem~\ref{th:main} identifies exactly when this parity obstruction occurs for arbitrary input and output lists.
\end{example}

\subsection{Relations with earlier results}

The circuit model is motivated by Feder's nonexpansive networks \cite{Feder,FederBook}.
On the graph side we use Bandelt's retraction theorem \cite{Bandelt}. The cube correspondence between majority closure, binary constraints and fixed sets is classical \cite{FederBook,Gregor6,Gregor7}. Section~\ref{sec:fixed} treats a given median graph, where additional obstructions occur, and determines the minimum fixed-point counts of all iterates simultaneously.

On the cut side the basic three-input gate in the proof is the contraction for monogamy of mutual information in Bao et al.\ \cite[Fig.~10]{Bao}. Their graph model already gives the three-party entropy cone. The seven real inequalities in \eqref{eq:test} are its familiar dual test when the four labels include the purifier.
The issue is to implement the transformation \emph{integrally}, with exactly the available input columns.
Hippel\"ainen \cite[Thm.~6.10]{Hipp} gives a grid criterion for star inequalities with arbitrary numbers of labels.
Grimaldi et al.\ \cite[Secs.~6--7]{GHHS} establish completeness for real contraction maps with general numbers of labels. Their result concerns real-valued outputs on Boolean inputs. For four labels we obtain the complete integer test and extend between whole real boxes. We make the change of models explicit in Sections~\ref{sec:cuts} and~\ref{sec:real}.

Makarychev and Makarychev \cite[Thm.~5.1]{MM} identify the worst cut sparsifier quality for $k$ terminals with the $k$-point Lipschitz extension constant from $\ell_1$ into $\ell_1$.
We give an elementary four-terminal computation and distinguish this worst-case number from the optimum for a specified map. For a fixed four-point metric our absolute extension problem varies the ambient space and restricts the targets to real $L^1$. Basso \cite{Basso} studies the problem with all Banach targets. We use the classical four-point rectangle with attached segments, as in \cite[Sec.~4]{Basso}, and give the required extension argument directly.

\subsection{Proof strategy}

Up to complement, the nonconstant columns of a four-row array are the four singleton cuts and three balanced cuts. The six distances and the cost determine all seven multiplicities.
A formal subtraction of the output inventory from the input inventory gives a list of elementary operations. Some operations would require columns that are absent. The main step combines several such operations into a single gate with available inputs. This permits a circuit at the original scale.

\subsection{What the four rows determine}\label{sec:guide}

There are three different optimization problems here. The first asks whether an assignment of values extends at unit cost in a cube. The second asks how expensive such a map is to build from small gates, even when it exists. The third allows real rather than binary coordinates and optimizes the Lipschitz constant itself. A single example distinguishes the first two. On the even words of $Q_3$ prescribe the four unit vectors of $Q_4$. The pair distances stay fixed and the cost drops by two. The extension exists, but every circuit for it under our wiring convention requires a gate with three inputs. Reversing the arrows gives the first obstruction in Example~\ref{ex:square}.

Here are the more precise results. A wire is \emph{varying on the list} if its four prescribed bits are not all the same. Let $N_x,N_y$ count these wires at the input and output. Define $\epsilon=1$ if some pair loss is odd, and zero otherwise. In the model of Section~\ref{sec:gatecount} with at most three inputs per gate, the minimum number of three-input gates is
\[
                 \max\{0,N_y-N_x+\epsilon\}
\]
whenever the prescription is feasible. The proof has to distinguish a binary gate that merely moves two varying bits from one that consumes some variation. A parity change forces a loss of at least one wire relative to the largest possible increase.

The discrete criterion has a second interpretation in terms of repeated columns. Suppose that some common positive repetition of the two arrays admits an extension. Then the possible repetition counts are all positive integers or just the even ones. In the second case, after removal of identical columns, the obstruction consists of exactly one square example together with a collection of elementary two-input operations. This description specifies the actual two arrays, up to orientations and order.

For a fixed source in a real $L^1$ space the optimum is the largest of seven ratios. If instead only the metric on the four source points is given, the guarantee over \emph{all} hosts uses the largest sum of opposite pair distances in place of the source cost. Section~\ref{sec:ambient} proves this using an explicit injective space. A nine-point host in Section~\ref{sec:nine} illustrates a distinction between these two statements. The distances and the actual center cost alone do not determine the optimum for an arbitrary given host.

We develop a finite test for any fixed number of real prescriptions in Section~\ref{sec:general}. For $k$ labels the test has at most $2^{2^{k-1}-1}$ source corners, independently of both ambient dimensions. It also gives an extension on the entire space from a table on those corners. This bound is useful conceptually even though it is too large to explain the efficiency of the four-label criterion. For four labels we will see explicitly why a much smaller test works.

Finally we distinguish prescribing values from prescribing the exact fixed set. In the former problem images of other points are free. In the latter one forbids all additional fixed points, and the intervals between the specified vertices determine which periodic points are unavoidable. We give a reconstruction from the fixed set, including an explicit formula for the minimum number of periodic orbits of each length.

\section{The discrete criterion}\label{sec:circuit}

For necessity, apply $F$ to each pair and to a minimizing center $z$.
If the costs agree then $F(z)$ minimizes the output sum and none of the four distances to $z$ can have decreased. In a bipartite graph,
\[
 d(u,v)\equiv d(u,z)+d(v,z)\pmod 2.
\]
Thus all six losses are even. This argument also applies to finite median graphs, which are bipartite by their isometric cube embeddings.

\subsection{The seven column counts}

Orient a singleton column $A_i$ to be one at row $i$ and zero elsewhere. For a balanced split $B=ij\mid kl$ either orientation may be used.
Write $\B$ for the three balanced splits and $a_i,b_B$ for the respective counts. Constant columns can be discarded on input and recreated on output. Complementing and permuting coordinates are isometries.
By counting columns,
\begin{align}
 C&=\sum_i a_i+2\sum_{B\in\B} b_B,\label{eq:cost}\\
 2a_i&=\sum_{j\ne i}D_{ij}-C,\qquad
 2b_{ij\mid kl}=C-D_{ij}-D_{kl}.\label{eq:inverse}
\end{align}
Indeed, a singleton at $i$ contributes three to its distance sum, every other singleton contributes one, and each balanced column contributes two. In the sum for an opposite pair of edges only the corresponding balanced split contributes less than its cost.

Let primes denote the output counts. Regard the six pairs as edges of the complete graph on the labels. The odd $s_{ij}$ form a cut, since the parity of each distance is the sum modulo two of the weights of its endpoints. Also $t\equiv s_{ij}+s_{kl}\pmod2$ by \eqref{eq:inverse}.
Consequently the odd edges form one of three patterns.
\begin{itemize}
\item The empty set occurs with $t$ even.
\item A star at a label $i$ occurs with $t$ odd.
\item The crossing edges of a balanced split $B$ occur with $t$ even and at least two by \eqref{eq:test}.
\end{itemize}
In the star case set $e_i=1$ at its center, and in the balanced case set $q_B=1$ at its split. All unspecified entries of $e,q$ are zero.
Define
\[
 v_{ij}=\lfloor s_{ij}/2\rfloor,\qquad
 P=\lfloor t/2\rfloor-\sum_B q_B,\qquad w_i=\sum_{j\ne i}v_{ij}.
\]
These integers are nonnegative. Subtracting the possible odd cut from the losses leaves edge losses $2v_{ij}$ and cost loss $2P$. Inverting as in \eqref{eq:inverse} gives
\begin{equation}\label{eq:stock}
 \boxed{\quad a_i=a'_i+e_i+w_i-P,\qquad
 b_{ij\mid kl}=b'_{ij\mid kl}+q_{ij\mid kl}+P-v_{ij}-v_{kl}.\quad}
\end{equation}
The odd cut is an accounting term. We have not assumed the corresponding column is presently available.

\subsection{Recovering an array from its numerical data}\label{sec:recover}

The inversion in \eqref{eq:inverse} is useful also when the input consists only of numbers. Denote the three opposite sums by $m_{ij\mid kl}=D_{ij}+D_{kl}$ and the four incident sums by $s_i^*=\sum_{j\ne i}D_{ij}$. These sums use the distances of a single list. We reserve lower-case $s_{ij}$ for losses between two lists.

\begin{proposition}\label{prop:reconstruct}
Given six nonnegative integers $D_{ij}$ and an integer $T$, a four-row array exists with distances $D_{ij}$ and cost $T$ in some binary cube if and only if
\begin{align*}
 &m_B\le T\le s_i^* &&(B\in\B,\ 1\le i\le4),\\
 &m_B\equiv T\equiv s_i^* \pmod2 &&(B\in\B,\ 1\le i\le4).
\end{align*}
The minimum possible number of coordinates is
\begin{equation}\label{eq:N}
                N=\frac{\sum_{i<j}D_{ij}-T}{2}.
\end{equation}
Up to coordinate permutations and complements there is just one array of that length. Every other one is obtained by adding constant columns.
\end{proposition}

\begin{proof}
The restrictions are necessary for the seven numbers in \eqref{eq:inverse} to be nonnegative integers. Conversely, construct an array with the indicated singleton and balanced multiplicities. To verify it, let $W=\sum_{i<j}D_{ij}$. Summing the four incident sums gives $2W$ and summing the three opposite sums gives $W$. Thus
\[
 \sum_i a_i=W-2T,\qquad \sum_B b_B=(3T-W)/2 .
\]
The array has cost $T$ and exactly the number of columns in \eqref{eq:N}. For a pair $ij$ with remaining labels $k,l$ its distance is
\[
 a_i+a_j+b_{ik\mid jl}+b_{il\mid jk}
 =\tfrac12(s_i^*+s_j^*-m_{ik\mid jl}-m_{il\mid jk})=D_{ij}.
\]
Every nonconstant column has one of the seven types and \eqref{eq:inverse} fixes its multiplicity. Constant columns play no role in either statistic.
\end{proof}

In particular the same four-point metric can have several inequivalent minimal descriptions when only the distances are prescribed and the cost may vary. For distances all equal to $2r$ with $r$ a positive integer, the allowable costs are
\[
                     4r,\ 4r+2,\ \ldots,\ 6r .
\]
At $T=4r+2j$ every singleton has multiplicity $r-j$ and every balanced type has multiplicity $j$. The endpoints are repetitions of the two equidistant configurations of Example~\ref{ex:square}. Later the entire real interval of costs will occur.

\begin{corollary}\label{cor:array}
Two arrays of the same dimensions with the same distances and cost, with rows compared in their given order, are carried to one another by an isometry of the whole cube. Arrays of arbitrary dimensions admit nonexpansive maps in both directions respecting the four marks precisely when those seven statistics agree.
\end{corollary}
\begin{proof}
Match nonconstant columns of each type and normalize their orientations. In equal dimensions the remaining constant columns match up to complement too. In unequal dimensions forget the source constants and supply the target constants. Necessity follows by applying the distance and cost inequalities in both directions.
\end{proof}

\subsection{Gates and their use}

Maintain \eqref{eq:stock} for the current array, with the output counts and $e,q$ fixed. We reduce $P$ one unit at a time, sometimes decreasing some $v_{ij}$ as well.

If $P=0$, take $v_{ij}$ pairs of columns $A_i,A_j$ for each $ij$ and replace each pair by its Boolean OR, producing $B_{ij\mid kl}$. The first identity supplies the singletons, and the second gives exactly the desired balanced counts plus $q$ after these operations. Delete the columns specified by $e,q$ and finish.

Now let $P>0$. Call a split missing if its count is zero.
For every missing split $ij\mid kl$,
\begin{equation}\label{eq:missing}
 v_{ij}+v_{kl}=P+b'_{ij\mid kl}+q_{ij\mid kl}\ \ge P.
\end{equation}
From each missing split select one edge with positive $v$. Let $d_i$ be the number of selected edges incident with $i$.
Decrease $P$ by one and the selected $v$'s by one each.
By \eqref{eq:stock} this requires consuming one of each present balanced type and changing the singleton counts by $1-d_i$. No column of a missing type is required.

\begin{enumerate}
\item \emph{All three balanced types present.} Their columns give four distinct words at mutual distance two, hence a whole parity class in $Q_3$. Map its four members to the four corresponding unit vectors of $Q_4$, and the other parity class to zero. Every edge maps to an edge. This is the monogamy gate \cite{Bao}, up to orientations.
\item \emph{One missing type.} Say the chosen edge is $ij$. The two present columns give all four corners of a square, with $k,l$ opposite. Send those two corners to the two unit vectors indexed by $k,l$ and the others to zero. Every edge again has image length one.
\item \emph{Two missing types.} The selected edges meet at some $i$ and omit $l$. The present split is $il\mid jk$. Orient it as the indicator of $\{i,l\}$ and take its XOR with $A_i$, obtaining $A_l$.
\item \emph{Three missing types.} A choice of one edge from each opposite pair is either a triangle or a star. A triangle on $i,j,k$ uses the complement of the OR of $A_i,A_j,A_k$ to produce $A_l$. A star at $i$ simply discards two copies of $A_i$.
\end{enumerate}

A gate with a single Boolean output is nonexpansive. For other gates it suffices to check edges since cube distance is path distance. Every operation acts on its indicated inputs alone. The sum metric therefore makes its product with the identity on all other wires nonexpansive.

\subsection{Availability of the singleton inputs}

There is no condition left to check in the first two cases.
We give the argument for the last two in reverse order.

\begin{lemma}
When all three balanced types are missing, there is a choice for which the triangle or star operation has all its inputs.
\end{lemma}
\begin{proof}
Call an edge available if $v_{ij}>0$. In particular $a_i=0$ implies $w_i\le P$ by \eqref{eq:stock}.

If all singleton types are present, use an available triangle if one exists. Otherwise choose any available edge from each split, obtaining a star. Replacing any star edge by its opposite would give a triangle. Thus the three opposite edges are unavailable, so each star edge has multiplicity at least $P$ by \eqref{eq:missing}. At the center $a_i\ge 3P-P\ge2$.

If only $A_i$ is missing, use the triangle avoiding $i$ if possible. Otherwise let $kl$ be an unavailable edge of that triangle. Its opposite $ij$ has multiplicity at least $P$. Since $w_i\le P$, we get $v_{ij}=P$ and $v_{ik}=v_{il}=0$. Hence $v_{jk},v_{jl}\ge P$ and the star at $j$ has both required singletons.

Finally suppose $A_i,A_j$ are missing, allowing further absences. Then
\[
 2P\ge w_i+w_j=2v_{ij}+(v_{ik}+v_{jl})+(v_{il}+v_{jk})
 \ge 2v_{ij}+2P.
\]
Thus $v_{ij}=0$, $v_{kl}\ge P$, $w_i=w_j=P$, and the two parenthesized totals equal $P$. It follows that
\[
 v_{ik}=v_{jk}=x,\qquad v_{il}=v_{jl}=P-x.
\]
Exchange $k,l$ so that $x\ge P/2$. Since $x$ is integral and $P>0$, the three star edges at $k$ are available and $a_k\ge w_k-P\ge 2x\ge2$.
\end{proof}

\begin{lemma}
When exactly two balanced types are missing, one can either supply the XOR gate or finish by deletions alone.
\end{lemma}
\begin{proof}
Choose two available edges meeting at a label with a singleton if possible. If this fails, every possible intersection $i$ has $a_i=0$ and $w_i\le P$. If a missing type has only one available edge, it already contributes at least $P$ to both ends. An available edge of the other missing type meets it and gives a contradiction.

Hence both edges of each missing type are available. Every label occurs as an intersection, so all $a_i$ vanish. Now
\[
 2\sum_{i<j}v_{ij}=\sum_iw_i\le4P.
\]
The two missing types require at least $2P$ in total. Equality follows, every $w_i=P$, and the edges of the remaining type have multiplicity zero. By \eqref{eq:stock} all $a'_i$ vanish, as do both missing output counts. The remaining split has its desired count plus $P$ and possibly $q_B$ extra copies. Delete the surplus.
\end{proof}

\begin{proof}[Completion of the cube part of Theorem~\ref{th:main}]
The lemmas ensure a legal operation or termination. Each regular operation realizes exactly the changes in \eqref{eq:stock} with nonnegative counts, so induction on $P$ applies. Restore column order, orientations and constants. Initially $P\le n$ and $\sum v_{ij}\le 3n$. Each operation is of bounded size, with a bounded number of orientation changes. Storing the wires in seven lists also gives linear construction time on a word RAM with indices of $O(\log(n+m+2))$ bits.
\end{proof}

\section{The exact number of three-input gates}\label{sec:gatecount}

We spell out the circuit convention since the count depends on it. At a step choose up to three distinct current wires. Replace these inputs by the outputs of an arbitrary nonexpansive map on the whole cube of the chosen arity. A wire may be discarded, but a consumed wire does not remain available unless it is itself among the outputs. Free operations are permutation of wires, complementation of individual wires, and insertion of constants. A circuit is a finite sequence of these steps. Parallel disjoint gates may of course be placed in any order. This convention permits several outputs per gate, as in the network formalism of \cite{Feder,FederBook}. The count below charges a gate according to its input arity even if a particular input happens to be constant on the four test rows.

Write $N(z)$ for the number of nonconstant columns on four rows $z$. For the prescribed data $(x,y)$ define
\[
 \epsilon(x,y)=
 \begin{cases}
 0&\text{if every pair loss is even},\\
 1&\text{otherwise}.
 \end{cases}
\]
We write $u_+=\max(u,0)$.

\begin{theorem}[Optimal ternary count]\label{th:ternary}
Under \eqref{eq:test} the minimum number of three-input gates realizing the prescription is
\begin{equation}\label{eq:gates}
 g(x,y)=\bigl(N(y)-N(x)+\epsilon(x,y)\bigr)_+
       =\left(P-\sum_{i<j}v_{ij}\right)_+ .
\end{equation}
Here $P,v$ in the last expression are the \emph{initial} parameters of \eqref{eq:stock}. There is a circuit achieving this count with total size $O(n+m+1)$, in which the only three-input gates used are copies of the monogamy gate.
\end{theorem}

\subsection{Variation and parity along a circuit}

\begin{lemma}\label{lem:wire}
A gate of at most two inputs cannot increase $N$. If it leaves $N$ unchanged, it preserves the parity of every distance between the four rows. A gate of three inputs increases $N$ by at most one. When it increases $N$ by one, all six distances are preserved exactly.
\end{lemma}
\begin{proof}
Wires outside the selected group are unchanged. Freeze every input in the group which is constant on the rows. The restriction is still nonexpansive, and it suffices to consider the resulting $r$ varying input coordinates.

If $r=0$, all output columns are constant. If $r=1$, the two possible input values are adjacent. Their outputs differ in at most one bit, with equality exactly when the distance between those outputs is one. In the equality case every pair distance is preserved on the four rows.

Let $r=2$. Walk around the entire input square, irrespective of which corners occur in the data. Every output bit which varies on the rows changes at least twice around this walk, since it returns to its initial value. At most one bit changes per step. There are at most two varying outputs, and if there are two then every step changes exactly one bit. Parity of output Hamming weight then alternates along each edge of the input square. Since the square is connected, this parity differs from the input weight parity by the same constant at all vertices. Pair distance parity is therefore preserved.

If $r=3$, a nonconstant column contributes either three or four to the sum of the six pair distances. Thus the total before the gate is at most twelve. Nonexpansiveness bounds the number of varying outputs by four. Four outputs varying on the rows require a total of at least twelve, so equality holds in the sum. None of the six summands can increase, and consequently none decreases. This argument applies to an arbitrary finite number of output positions.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{th:ternary}]
By the lemma, $g$ ternary gates can increase the count by at most $g$. If the net increase equals $g$, every ternary gate must increase the count by one and every other operation must preserve it. Parity of every pair distance survives the circuit in that case. An odd loss therefore forces the net increase to be at most $g-1$. This proves the first lower bound in \eqref{eq:gates}.

For the identity in that formula add all seven equations \eqref{eq:stock}. Each $v$ occurs twice with a plus sign in the singleton counts and once with a minus sign in the balanced counts. The total contribution of $e,q$ is $\epsilon$. Thus
\[
 N(x)-N(y)=\epsilon+\sum_{i<j}v_{ij}-P.
\]
\end{proof}

\subsection{Avoiding unnecessary ternary gates}

The existence proof uses a three-input gate as soon as all three balanced columns are present. To optimize the count one has to spend pair losses first, even when no balanced column is missing.

\begin{proof}[Upper bound in Theorem~\ref{th:ternary}]
At any stage write $V=\sum v_{ij}$ and $G=(P-V)_+$. We give a construction using exactly $G$ further ternary gates. The case $P=0$ is the OR construction already given. For $P>0$ consider the current balanced counts.
\begin{enumerate}
\item If no type is missing and $V=0$, apply the monogamy gate. The new parameter is $P-1$, with $V$ still zero. This uses one ternary gate and reduces $G$ by one.
\item If no type is missing and $V>0$, select any $ij$ with $v_{ij}>0$. Leave the type $ij\mid kl$ untouched. On the other two balanced types apply the square gate of the one-missing case. This adds $A_k,A_l$ and removes just those two balanced columns. Equation~\eqref{eq:stock} holds with $P,v_{ij}$ both lowered by one, so $G$ is unchanged.
\item If $r\ge1$ types are missing, the inequalities \eqref{eq:missing} give $V\ge rP$, since the edge pairs for different types are disjoint. Hence $G=0$. Apply the selection argument of Section~\ref{sec:circuit}. The shortcut by deletion terminates with no new charge. Otherwise $P$ drops by one and $V$ by $r$, leaving $V-r\ge r(P-1)$. The square and XOR gates have two inputs. The triangle operation can be realized by two successive binary OR gates followed by a complement. Deletions require no ternary gate.
\end{enumerate}
These are legal operations on whole cubes and do not copy a wire. Induction on $P$ gives the claimed count. The extra operations per step are bounded by an absolute constant.
\end{proof}

\begin{corollary}\label{cor:binary}
Among feasible prescriptions, a binary circuit suffices precisely when $N(y)<N(x)$ or when $N(y)=N(x)$ and every loss is even. In particular, gates of arity three are indispensable in general.
\end{corollary}
\begin{proof}
Use \eqref{eq:gates}. The monogamy gate itself takes three varying columns to four.
\end{proof}

\subsection{Examples and simultaneous repetition}

First add a singleton $A_1$ to the three balanced input columns of the monogamy gate, leaving its four output columns unchanged. Both sides now have four varying wires. The input cost is seven, the output cost four. The three edges at label $1$ have loss one and the other three have loss zero. Deleting the extra wire and applying the monogamy gate works, and the parity term in \eqref{eq:gates} proves optimality. A dimension comparison alone would miss the need for the gate.

Take two identical copies of this prescription. All losses are now even, and binary gates suffice. Here is the actual circuit. Use the square construction with edge $12$ on one copy each of $13\mid24$ and $14\mid23$. This produces $A_3,A_4$. With edge $13$ use $12\mid34$ and the remaining $14\mid23$ to produce $A_2,A_4$. Finally edge $14$ uses the last $12\mid34$ and $13\mid24$ to produce $A_2,A_3$. The two original $A_1$ wires were never needed, and together with the new wires give the two copies of the output. The ability to mix different copies matters even for a problem with no scale obstruction to existence.

More generally let $g_h$ be the optimum for $h$ simultaneous copies, prescribing just four rows, each obtained by repeating the corresponding row $h$ times. This is different from specifying the entire product of the four-element lists. Write $\Delta=N(y)-N(x)$. If the six pair losses and cost loss are nonnegative, then whenever $g_h$ is finite,
\[
 g_h=\begin{cases}
 (h\Delta)_+ & h\ \text{even},\\
 (h\Delta+\epsilon)_+ & h\ \text{odd}.
 \end{cases}
\]
Indeed, every varying wire occurs $h$ times and the pair losses multiply by $h$. The criterion \eqref{eq:test} ensures finiteness for even $h$, and for odd $h$ precisely when the original prescription is feasible. Consequently the asymptotic charge per copy along feasible repetitions is $\Delta_+$, attained already at every even repetition.

The count can also be read without recovering all the columns. Put $s_{\rm tot}=\sum_{i<j}s_{ij}$. By \eqref{eq:N},
\[
                    2\Delta=t-s_{\rm tot}.
\]
For instance, equality of all pair distances forces the exact charge to be half the cost drop. The drop is necessarily even by the same formula. Each unit of charge can be identified concretely in this case. At every step $V=0$, and if $P>0$ a missing split would contradict \eqref{eq:missing}. One just takes a copy of every balanced type and replaces the three by the four singletons until the desired cost is reached.

\section{Passage to median graphs}\label{sec:median}

A \emph{median graph} is a connected graph in which every triple has a unique vertex on shortest paths between all three pairs. A nonexpansive retraction of a space to a subspace fixes that subspace pointwise and has image in it.

We give the embedding and retraction argument in detail, since the coordinates of the embedding are needed again when describing fixed points. The classical results here are the halfspace description of isometric cube embeddings \cite{Dj} and Bandelt's retraction theorem \cite{Bandelt}. Graphs have the unweighted shortest path metric. The interval $[x,y]$ consists of all vertices on at least one shortest path from $x$ to $y$. A subset is convex if it contains the interval between any two of its elements.

\subsection{Coordinates from edges}

\begin{lemma}\label{lem:half}
Let $ab$ be an edge of a finite median graph. The sets
\[
 W_a=\{v:d(v,a)<d(v,b)\},\qquad W_b=\{v:d(v,b)<d(v,a)\}
\]
partition the vertices and are convex.
\end{lemma}
\begin{proof}
The median of $v,a,b$ is $a$ or $b$ since $[a,b]=\{a,b\}$. In the former case $d(v,b)=d(v,a)+1$ and in the latter the reverse equation holds. In particular the distances to any fixed vertex change by exactly one across every edge. This proves bipartiteness as well.

If convexity fails, choose a shortest possible geodesic with endpoints in $W_a$ but some vertex in $W_b$. Among ties minimize the sum of distances of its vertices to $a$. All its internal vertices must belong to $W_b$, since otherwise we can shorten the counterexample. Crossing from $W_a$ to $W_b$ increases the distance to $a$ by one. Indeed a decrease by one would give a decrease by three in distance to $b$. Thus the first step increases the distance to $a$ and the last decreases it.

Take a local maximum $z$ of height $h=d(a,z)$ with preceding and following vertices $u,v$ of height $h-1$. The distance from $u$ to $v$ is two. Their median $z'$ with $a$ cannot equal $u$ or $v$, since they have equal height. It is a common neighbor of height $h-2$. Replacing $z$ by $z'$ gives a walk of the same minimum length and hence a geodesic. If the original length exceeds two, at least one other internal vertex remains in $W_b$, contradicting the secondary minimum.

In the length-two case both $u,v$ belong to $W_a$ and have distance $h$ to $b$. We have $d(b,z)=h-1$. Also $d(b,z')\le 1+d(a,z')=h-1$, with equality forced by adjacency to $u$. Thus $z,z'$ are distinct medians of $u,v,b$, impossible. Interchanging $a,b$ proves the assertion on the other side.
\end{proof}

\begin{proposition}\label{prop:embed}
One coordinate for each distinct unordered split $\{W_a,W_b\}$ embeds a finite median graph isometrically in a cube. The image is closed under coordinatewise majority.
\end{proposition}
\begin{proof}
Choose either orientation for each split and record membership in the selected side. An edge $uv$ crosses only its own split. In fact, for any convex bipartition separating $u,v$, every vertex $w$ on the side of $u$ must be nearer to $u$. Otherwise a shortest path from $w$ to $u$ through $v$ contradicts convexity. The symmetric statement applies on the other side, proving that the bipartition is the one from $uv$.

A shortest path crosses a given split at most once by convexity. Its length therefore equals the number of coordinates separating its endpoints, as desired. In a cube the coordinates common to two endpoints are fixed throughout their interval. For three vertices the three pair intervals consequently prescribe exactly their majority word, which lies in each of these intervals. The image of the graph median must be that word.
\end{proof}

\subsection{Binary constraints and retractions}

We use the binary constraint description in \cite{FederBook,Gregor6,Gregor7}. After complementing coordinates to put zero in the set, an implication $i\Rightarrow j$ forbids $10$ at positions $(i,j)$, while a prohibition forbids $11$. A pinned zero is a one-position constraint.

A nonempty majority-closed set of words is determined by its projections onto one or two coordinates. Indeed suppose every such restriction of a word is realized. Induct on the number of specified coordinates. For at least three, choose three distinct positions and use induction to find witnesses each omitting one of them. Their majority realizes all specifications. With zero present, the only constraints needed are pinned zeros, implications between ones, and prohibitions on pairs of simultaneous ones.

We will also use the following explicit retraction. A connected majority-closed subset containing zero is a nonexpansive retract of its cube. First pin its constant coordinates. After dropping the pinned positions and constraints already satisfied by these pins, an implication cycle identifying two distinct bits is impossible, since a path that changes their common value must change one of them first. Order bits so that each prerequisite precedes the bit requiring it. In a fixed round of corrections inspect all constraints once. For a violated implication, interchange the two bits, moving a one to an earlier place. For a violated prohibition replace $11$ by $00$. Each local map, fixing the other three patterns, is nonexpansive on a square. Every correction strictly decreases the sum of the positions of active bits. Iterating a fixed number of rounds greater than its initial upper bound works simultaneously for all inputs. The resulting map fixes every admissible word, as required.

The retraction procedure uses a common schedule, independent of the input. For clarity, in the implication square it changes $10$ to $01$. The two adjacent unchanged words $00,11$ remain adjacent to the replacement, and the two remaining edges are unchanged. For a prohibition it changes $11$ to $00$, whose neighbors are exactly the old neighbors. A product with untouched coordinates is therefore still nonexpansive. A pass making no change means that all constraints hold simultaneously. Otherwise the integer potential has dropped at least once. For $r$ unpinned coordinates, $1+r(r+1)/2$ passes suffice, including a final pass with no change. Complementing back gives a retraction for any connected majority-closed set.

\begin{proof}[Median graph part of Theorem~\ref{th:main}]
By Bandelt \cite{Bandelt}, embed each finite median graph isometrically as a retract of a cube, treating a one-vertex graph separately. The ambient cube has the same center cost for each list as its graph. Indeed inclusion can only decrease the infimum, and retracting any candidate center cannot increase any of its four distances. Apply the cube criterion, restrict to the source graph, and compose with the target retraction.
\end{proof}

\begin{corollary}\label{cor:k}
For finite median graphs and an integer $k\ge1$, the prescription has a $k$-Lipschitz extension if and only if
\[
 kD_{ij}(x)\ge D_{ij}(y),\qquad kC(x)\ge C(y),
\]
and equality of the costs after this scaling forces every $kD_{ij}(x)-D_{ij}(y)$ to be even. If a prescription is consistent, its optimum is attained and is an integer.
\end{corollary}
\begin{proof}
The maximum image distance across an edge is the Lipschitz constant of a map on a connected graph with at least two vertices. If equality of costs holds, all distances to a minimizing center must scale by $k$, giving parity as before.
For sufficiency use the $k$-fold Cartesian power of the source, a median graph by taking coordinatewise medians. Its diagonal list has distances and cost multiplied by $k$. Apply the theorem and precompose with the diagonal. Consistency means equal inputs have equal prescribed outputs, so some extension as a function exists. Constant maps, including the one-vertex source case, have optimum zero when permitted.
\end{proof}

\begin{corollary}\label{cor:rounding}
For a consistent nonconstant prescription put
\[
 L_0=\max\left\{\max_{i<j:\,D_{ij}(x)>0}\frac{D_{ij}(y)}{D_{ij}(x)},
                         \frac{C(y)}{C(x)}\right\},\qquad b=\lceil L_0\rceil.
\]
The optimum is $b+1$ exactly when $bC(x)=C(y)$ and some $bD_{ij}(x)-D_{ij}(y)$ is odd. In all other cases it is $b$.
\end{corollary}
\begin{proof}
Consistency and nonconstancy imply $C(x)>0$ and $b\ge1$. Corollary~\ref{cor:k} rules out all smaller integer budgets. At $b+1$ the cost inequality is strict, so that the test always passes there.
\end{proof}

The penalty in this rule can occur at any positive integer $b$. Start with unit vectors as inputs. For the output take the four corners of a square followed by $b-1$ copies of the original unit-vector array. Its cost is $4b$, its opposite distances are $2b$ and its adjacent distances $2b-1$. Thus the real lower bound is $b$ while the graph optimum is $b+1$. This procedure repeats columns on one side in the test of the Lipschitz budget, unlike the simultaneous repetitions used to count gates.

\section{Contractions for four terminals}\label{sec:cuts}

A finite undirected graph $G$ has nonnegative edge capacities and four designated vertices labeled $1,2,3,4$. For an unoriented split $U$ of the terminals into two nonempty classes, let $h_G(U)$ be the minimum capacity of a cut inducing that split.
Use one split for each nonconstant column of a four-row Boolean array $x$, with repeats counted, and put
\[
 H_G(x)=\sum_i a_i h_G(A_i)+\sum_{B\in\B} b_B h_G(B).
\]
Choosing a purifier and orienting columns away from it gives the three-party graph model of \cite{Bao}. Complementing any column has no effect.
For an integer $k\ge1$ let $x^{[k]}$ repeat each column $k$ times. We use the full Boolean cubes, including words never realized by a particular choice of graph cuts.

\begin{theorem}\label{th:scale}
The inequality $H_G(x)\ge H_G(y)$ holds for every such graph if and only if $s_{ij}\ge0$ for every pair and $t\ge0$.
For valid data the positive integers $k$ admitting a nonexpansive map of full cubes from $x^{[k]}$ to $y^{[k]}$ on the marked rows are exactly
\[
 \begin{cases}
  2\mathbb Z_{>0},&t=0\text{ and at least one }s_{ij}\text{ is odd},\\
  \mathbb Z_{>0},&\text{otherwise}.
 \end{cases}
\]
\end{theorem}
\begin{proof}
Test a graph consisting of a single unit edge between terminals $i,j$ and two isolated terminals. Its functional is $D_{ij}$. The unit star with one auxiliary center gives $C$.

Conversely the seven inequalities imply \eqref{eq:test} for the doubled arrays. To see why the resulting map proves the cut inequality, choose a minimum cut for each input column, orienting it as prescribed and using a constant labeling for any constant column. The vertices now carry words. Apply the map to every word. On each edge the number of separating columns can only decrease. Multiplying by capacity and summing proves $2H_G(x)\ge 2H_G(y)$, since each output labeling costs at least the corresponding minimum. This is the graph contraction argument of \cite{Bao}. Finally apply Theorem~\ref{th:main} to the $k$-fold repeated arrays, whose losses are $ks_{ij},kt$.
\end{proof}

\begin{corollary}[Form of every exception]\label{th:only}
After canceling identical columns, discarding constants and allowing complements and permutations, every valid inequality without a scale-one contraction is a disjoint sum of one square example and copies of the two-input prescription $(A_i,A_j)\mapsto B_{ij\mid kl}$ implemented by OR.
\end{corollary}
\begin{proof}
Here $t=0$ and the odd losses form the crossing edges of a balanced split $B_0$. The square example uses each singleton once as input and the two balanced splits other than $B_0$ as outputs. Labels on the same side of $B_0$ go to opposite corners. Its loss is one on the crossing edges and zero elsewhere. Each OR prescription has cost loss zero and distance loss two on $ij$ alone. Take $\lfloor s_{ij}/2\rfloor$ such prescriptions per pair. This gives exactly the prescribed losses. Equation~\eqref{eq:inverse} determines the signed differences of column counts uniquely. All inputs in the sum are singletons and all outputs are balanced. Thus after cancellation the counts agree on each side. Conversely the obstruction persists for every such sum, even with common columns restored.
\end{proof}

Thus the known square example is representative of the entire obstruction at four terminals. A presentation with equal occurrences of each party on the two sides, after all columns are oriented away from the purifier, has $s_{i4}=0$ for a purifier labeled $4$. The odd edges form a cut, so all losses are even. Such a valid balanced presentation always works at unit scale. Larger numbers of labels admit different obstructions, including the balanced and superbalanced examples in \cite{Hipp}. The theorem concerns integral unit columns. A model which forbids splitting an output of integer weight into unit bits imposes a further constraint.

\subsection{The best cut sparsifier on the terminals}

Write $u_i=h_G(A_i)$ and $p_B=h_G(B)$, with totals $U=\sum u_i$ and $V=\sum p_B$.
A graph $K$ on the four terminals alone has quality at most $\lambda\ge1$ if
$h_G\le h_K\le\lambda h_G$ on every split. The restriction on vertices matters. With one extra vertex the classical construction of Chaudhuri et al.\ \cite{CSWZ} gives an exact mimicking network.

\begin{proposition}
If $U>0$ the minimum quality equals $V/U$. Its worst value is $3/2$. If $U=0$ the zero graph is exact.
\end{proposition}
\begin{proof}
The monogamy gate gives $V\ge U$. Also $p_{ij\mid kl}\le u_i+u_j$ by taking the union of two isolating cuts, and likewise for $k,l$. Hence $2p_B\le U$ and $V\le 3U/2$.
For any graph on terminals alone, each edge counts twice in each total, so the totals agree. This gives the lower bound on quality.

Set $u'_i=(V/U)u_i$. Give edge $ij$ weight
\[
 w_{ij}=\tfrac12(u'_i+u'_j-p_{ij\mid kl})\ge0.
\]
Summation over $j\ne i$ gives $u'_i$ since $\sum u'_i=V$. Consequently the cut separating $ij$ from $kl$ has weight $u'_i+u'_j-2w_{ij}=p_{ij\mid kl}$. This proves attainment. The unit star realizes the upper bound.
\end{proof}

\subsection{An exact decomposition and its equality cases}

We record the relation between the preceding construction and the known four-terminal cone \cite{Bao,CSWZ}. Let $E^{ij}$ denote the vector of seven cut values for the single edge $ij$ of capacity one, and $Z$ the vector for the unit star. The singleton coordinates of $Z$ are one and the balanced coordinates two.

\begin{proposition}\label{prop:cuts}
Every terminal cut vector $h_G$ has a unique expansion in these seven vectors. The expansion is nonnegative and has the explicit form
\begin{equation}\label{eq:star}
 h_G=\sum_{i<j}\rho_{ij} E^{ij}+\gamma Z,\qquad
 \rho_{ij}=\frac{u_i+u_j-p_{ij\mid kl}}2,\qquad
 \gamma=\frac{V-U}{2}.
\end{equation}
Conversely, every nonnegative combination is a terminal cut vector. In particular the exact gap for any pair of arrays is
\[
                 H_G(x)-H_G(y)=\sum_{i<j}\rho_{ij}s_{ij}+\gamma t.
\]
\end{proposition}
\begin{proof}
The signs were established in the preceding proof. For each fixed $i$ the sum of the $\rho_{ij}$ over its three incident edges equals
\[
                    \tfrac12(2u_i+U-V)=u_i-\gamma.
\]
Adding the star contribution gives $u_i$. A balanced cut isolating $ij$ together has value $(u_i-\gamma)+(u_j-\gamma)-2\rho_{ij}$ on the edge part, and adding $2\gamma$ produces $p_{ij\mid kl}$. Conversely the functional $(V-U)/2$ takes value one on $Z$ and vanishes on each edge vector. The functional defining $\rho_{ij}$ vanishes on $Z$ and is the coordinate selector for $E^{ij}$ among edge vectors. This proves uniqueness. Realize any such combination by the six terminal edges and one additional vertex joined to every terminal with capacity $\gamma$. The only minimization is the choice of side for this additional vertex, so the values add exactly. Pairing with the signed difference of the column multiplicities proves the last assertion.
\end{proof}

For a valid inequality, equality on an individual graph now has a term-by-term test. Each positive edge coefficient must have zero corresponding distance loss, and a positive star coefficient requires equality of the two center costs. This test makes sense even for graphs where many different cuts are optimal. For instance, a graph with all seven coefficients positive forces equality of the two arrays after removal of constants and identification up to orientation and order.

\begin{corollary}\label{cor:sparsest}
For $U>0$ the optimal sparsifier using only terminal vertices is unique up to consolidation of parallel edges and removal of loops. If its quality is at least $3/2-\eta$, where $\eta\ge0$, then
\[
 \sum_{i<j}\rho_{ij}\le \eta U,\quad
 |u_i-U/4|\le \eta U/2,\quad
 0\le U/2-p_B\le \eta U .
\]
The value $3/2$ occurs exactly for a positive multiple of the unit star vector.
\end{corollary}
\begin{proof}
At optimum the singleton and balanced totals of the terminal graph coincide. The former is at most $(V/U)U=V$, and the latter at least $V$. Hence every singleton upper bound and every balanced lower bound is attained, including bounds equal to zero. The edge formula then determines every weight.

Write $R=\sum\rho_{ij}$. Since $U=2R+4\gamma$ and $V=2R+6\gamma$, we have $R=3U/2-V$. Each singleton lies between $\gamma$ and $\gamma+R$, a symmetric interval about $U/4$. Each balanced value lies between $2\gamma$ and $2\gamma+R=U/2$. These intervals give the claimed estimates and equality characterization.
\end{proof}

For example, add a single edge of weight $a$ between labels $1,2$ to a star of arm length $b$ (edge capacity $b$). The singleton values are $a+b,a+b,b,b$, and the balanced values are $2b,a+2b,a+2b$. Provided $a+b>0$, the optimal quality is
\[
                        1+\frac{b}{a+2b}.
\]
For the balanced cut $12\mid34$ the deficit from $U/2$ is exactly $a$, and the four singleton deviations have magnitude $a/2$. Thus both coordinate bounds are sharp when $\eta=3/2-V/U$.

\section{Extensions on real spaces}\label{sec:real}

All $L^1$ spaces below consist of real functions on arbitrary measure spaces, modulo equality almost everywhere. Use the conventions $0/0=0$ and $a/0=+\infty$ for $a>0$.
\begin{theorem}\label{th:real}
For lists $x,y$ in real $L^1$ spaces $X,Y$, respectively, the least Lipschitz constant of a global map $X\to Y$ extending the prescription is
\begin{equation}\label{eq:real}
 L=\max\left\{\max_{i<j}\frac{D_{ij}(y)}{D_{ij}(x)},\
                 \frac{C_Y(y)}{C_X(x)}\right\}.
\end{equation}
Every finite optimum is attained by a map factoring through a box with at most seven coordinates in the sum metric.
\end{theorem}

\subsection{Reduction to a box of cut coordinates}

The representation of a finite $L^1$ metric by nonnegative cut weights is classical \cite[Ch.~4]{DL}. The extension problem needs one more feature. We must be able to transport an arbitrary candidate extension between the old host and the new box. A representation isometric only on the marks does not ensure this, as the two equilateral lists in Example~\ref{ex:square} show. We give maps of the full spaces in both directions that are inverse on the marks.

For $k\ge2$ labels let $\mathcal U$ be the $2^{k-1}-1$ unordered splits into two nonempty classes, once and for all oriented by choosing one side $S_U$ of each split. For nonnegative masses $\alpha_U$ define the box and its marked corners
\[
 B(\alpha)=\prod_{U\in\mathcal U}[0,\alpha_U],\qquad
 c_i(\alpha)_U=\alpha_U\one_{\{i\in S_U\}}.
\]
Always use the sum metric on a box. For $k=4$ the distance and cost formulas \eqref{eq:cost}--\eqref{eq:inverse} apply verbatim with real masses, by minimizing separately on each interval.

\begin{lemma}\label{lem:box}
For any $k$ marked functions $x_i$ there are masses $\alpha$ and nonexpansive maps $X\to B(\alpha)$ and $B(\alpha)\to X$ taking the marked points to one another in the indicated order. In particular all pair distances and the center cost (using the sum over all $k$ marks) agree, and the infimum in the definition of the cost is attained.
\end{lemma}
\begin{proof}
Choose measurable representatives taking finite real values everywhere, modifying them on null sets if needed. At each point of the measure space sort the $k$ values, breaking ties by label. For each of the $k-1$ consecutive gaps $g=[l_g,r_g]$ let $h_g=r_g-l_g$. The labels above the gap in the ordering define one side of a cut $U(g)$. Call the gap positive in orientation if that side is $S_{U(g)}$, reversed otherwise. All this data is measurable. Put
\[
 \alpha_U=\int\sum_{g:\,U(g)=U}h_g.
\]
These numbers are finite since the range of the $k$ functions is bounded by the sum of their absolute values.

For a scalar $v$ let $p_g(v)=\min(h_g,\max(0,v-l_g))$ in positive orientation and replace this value by its complement in $[0,h_g]$ in reversed orientation. The first map has coordinates $\int\sum_{g:\,U(g)=U}p_g(f)$. It preserves the marks and is nonexpansive since the gap interiors are disjoint, so $\sum_g|p_g(v)-p_g(w)|\le |v-w|$ pointwise.

In the other direction, for $z\in B(\alpha)$ start at the pointwise minimum and add $h_g z_{U(g)}/\alpha_{U(g)}$ for each positive gap and $h_g(1-z_{U(g)}/\alpha_{U(g)})$ for each reversed gap, omitting zero-mass types. These omitted lengths vanish almost everywhere. At $c_i$ we add precisely the lengths below $x_i$, so the marks are correct. The difference in $L^1$ is bounded by the sum of the coordinate differences by integration. Both maps respect almost-everywhere equivalence. Applying them to candidate centers in both directions proves equality of costs, with attainment by the image of a minimizing box point.
\end{proof}

\subsection{From integer circuits to real boxes}

Return now to four marks.

\begin{lemma}\label{lem:realbox}
If the six distances and the center cost weakly decrease from the marked corners of $B(\alpha)$ to those of $B(\beta)$, then a nonexpansive extension between the whole boxes exists. One can use a polynomial map on the box.
\end{lemma}
\begin{proof}
First let the masses be rational. Multiply both arrays by a common even multiple of all denominators so that all lengths are even integers. A side of integer length $r$ is represented by $r$ bits, with all bits equal at each marked corner. The resulting cube lists satisfy the parity test since all distances are even. Obtain a cube map $F$ from Theorem~\ref{th:main}.

For a point in the scaled input box set each bit of a length-$r$ bundle independently to one with probability $z_U/r$, omitting zero bundles. Apply $F$ and return the expected sum of output bits in each bundle. This is polynomial in the input coordinates, has the required range, and preserves the prescribed corners. For two input points use the same independent uniform random numbers at corresponding bits. The expected Hamming distance before applying $F$ is exactly the sum distance between the points. The distance between output expectations is at most the expected Hamming distance after applying $F$. Thus the resulting deterministic map is nonexpansive. Undo the common scaling.

For real masses consider the pairs $(\alpha,\beta)$ in the nonnegative orthant satisfying the seven linear inequalities. Their coefficients are integers. Every such pair is a finite nonnegative linear combination of rational pairs satisfying the same inequalities. Indeed, intersect this cone with the hyperplane on which the sum of the fourteen coordinates is one. The resulting bounded polytope has rational vertices by solving the active equalities. To express a nonvertex as a combination of vertices, move in both directions along a nonzero vector preserving its active equalities until a further inequality becomes tight. Iterate on faces of smaller dimension. Rescale the result, treating the origin separately.

Absorb each positive coefficient into the two associated boxes by a common homothety, preserving the polynomial nonexpansive map just constructed. Write the resulting masses as $\alpha=\sum_h\alpha^h$, $\beta=\sum_h\beta^h$.
Split coordinate $z_U$ into the pieces $z_U\alpha^h_U/\alpha_U$, all zero if $\alpha_U=0$. This is an isometry into the sum product of the input boxes. Apply the individual maps and add their outputs coordinatewise, a nonexpansive operation. Both splitting and summation preserve the marked corners. This also proves polynomiality without any limiting step.

One may instead obtain a piecewise affine extension. In the rational construction use one common uniform threshold for all bits, setting each bit to one below its prescribed probability. The expected Hamming distance under the common coupling is unchanged. On each region of fixed probability ordering the expectation is a sum of fixed outputs multiplied by successive threshold differences. The finite splitting construction preserves piecewise affinity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:real}]
Any extension satisfies the pair bounds. Applying it to a minimizing center gives the last bound. If $L$ is infinite two identical inputs have different prescriptions, and if $L=0$ a constant map suffices. Otherwise divide the target functions by $L$, use Lemmas~\ref{lem:box} and~\ref{lem:realbox}, and multiply the output by $L$.
\end{proof}

\section{A finite test for any number of real prescriptions}\label{sec:general}

There are two useful finite problems associated with the reduction to boxes. In one, the unknowns are the images of the corners of the source box. In the other they are capacities of a graph that witnesses failure. We state both since either can be much smaller for a particular example. The real contraction theorem of Grimaldi et al.\ \cite[Theorem~3 and its proof]{GHHS} is the source for the equivalence between a Boolean input table with real outputs and validity for all terminal cut functions. We give the details needed to pass between this result, maps defined on whole real spaces, and a problem with a specified host metric.

Let $k\ge2$. For each unordered bipartition $U$ of $[k]=\{1,\ldots,k\}$ into two nonempty classes choose a side $S_U$, the same for both lists. We use the masses $\alpha,\beta$ provided by Lemma~\ref{lem:box}. Discard zero-length coordinates when taking corners. First check consistency, and delete repeated assignments so the source marks are distinct. The cases with no remaining constraints or just one distinct prescribed input have constant solutions. Repeated target marks are allowed throughout.

\subsection{The table and the interpolation}

The two interpolations below are the multilinear extension of a set function \cite{Owen} and its Lov\'asz extension \cite{Lovasz}, used separately on the output coordinates after scaling the input. For a nonzero value at the empty set one first subtracts that value and adds it back after interpolation. No submodularity assumption is needed for the Lipschitz estimate.

Let $I=\{U:\alpha_U>0\}$, $J=\{U:\beta_U>0\}$ and $r=|I|$. Write $V_\alpha$ for the corner set of $B(\alpha)$. Two corners are adjacent if they differ in just one position. An edge $vw$ in direction $U$ has length $\alpha_U$. Even for very unequal side lengths the shortest path metric of these edges is exactly the sum metric on the corners. Every differing position must be changed, and changing each of them once realizes the distance.

\begin{theorem}\label{th:corners}
For $k$ marked inputs and outputs in two real $L^1$ spaces, the extension optimum is the minimum $L\ge0$ subject to the following finite constraints:
\begin{align}
 0\le z_{v,T}&\le\beta_T &&(v\in V_\alpha,\ T\in J),\nonumber\\
 z_{c_i(\alpha),T}&=\beta_T\one_{\{i\in S_T\}} &&(1\le i\le k,\ T\in J),\label{eq:table}\\
 \sum_{T\in J}|z_{v,T}-z_{w,T}|&\le L\alpha_U &&(vw\text{ an edge in direction }U).\nonumber
\end{align}
The boxes admit an optimal map affine in each variable separately, of total degree at most $r\le 2^{k-1}-1$. They also admit an optimal continuous piecewise affine map, affine on each of at most $r!$ simplices. For rational masses one may take the optimum and all table entries rational.
\end{theorem}

\begin{proof}
A global extension, precomposed and postcomposed with the appropriate maps in Lemma~\ref{lem:box}, restricts to a feasible table. Conversely, given such a table $v\mapsto z_v$, use the same lemma to reduce the extension task to the two whole boxes. By paths the table is $L$-Lipschitz between all corners.

For $p\in B(\alpha)$ write $\theta_U=p_U/\alpha_U$ for $U\in I$. Choose a random corner $v(p)$ whose coordinate $U$ equals $\alpha_U$ when a uniform threshold $t_U\in[0,1]$ is less than $\theta_U$, and equals zero otherwise. Only marginal uniformity is needed. Put
\[
                                F(p)=\mathbb E z_{v(p)} .
\]
The box is convex, and at a corner the chosen vertex equals it almost surely. Couple the choices for $p,p'$ with the same thresholds. Then
\begin{align*}
 \|F(p)-F(p')\|_1
 &\le\mathbb E\|z_{v(p)}-z_{v(p')}\|_1\\
 &\le L \sum_{U\in I}\alpha_U
               \Pr\bigl(v(p)_U\ne v(p')_U\bigr)
 = L\|p-p'\|_1.
\end{align*}
For independent thresholds, writing $v_A$ for the corner with upper coordinates precisely in $A$, we have the polynomial
\[
 F(p)=\sum_{A\subseteq I}z_{v_A}
              \prod_{U\in A}\theta_U\prod_{U\notin A}(1-\theta_U).
\]
For a single common threshold, order the probabilities as $\theta_1\ge\cdots\ge\theta_r$ after relabeling. With $\theta_0=1,\theta_{r+1}=0$ the formula is instead
\[
 F(p)=\sum_{j=0}^r(\theta_j-\theta_{j+1})z_{v_{\{1,\ldots,j\}}}.
\]
At a tie the corresponding intermediate coefficients vanish. The formulas agree across the faces shared by the ordering regions. Each region is the simplex of the displayed chain of vertices, as the nonnegative coefficients sum to one and give exactly the coordinates of $p$ on that chain.

For existence fill all unprescribed corners arbitrarily in the box. This gives a finite bound on $L$, since all edges retained have positive length. Restrict to $L$ between zero and an integer larger than that bound. Replace each absolute value with a variable majorizing both signs of the difference, using that variable in the corresponding edge sum. The new variables are bounded by the edge inequalities. Thus we minimize on a nonempty compact polytope. For rational data a vertex of the minimizing face is rational, since it is a vertex of the original polytope, determined by independent active constraints. Such a vertex exists by the face argument of Lemma~\ref{lem:realbox}.
\end{proof}

The table has $2^r|J|$ real entries. The edge test has $r2^{r-1}$ rows before linearizing absolute values, for $r\ge1$. These numbers depend on how many different cuts occur, whereas the integer construction in Section~\ref{sec:circuit} uses their actual multiplicities. For four marks even very large multiplicities require at most 128 corners for the real test. The formula of Theorem~\ref{th:real} removes these unknowns altogether. The interpolation here also sharpens the polynomial conclusion of Lemma~\ref{lem:realbox} to degree at most seven, independent of denominators.

\subsection{A graph witness in the given host}

Let $X$ be an arbitrary metric space, with distinct marks $x_1,\ldots,x_k$. Keep the real $L^1$ target and its marked box $B(\beta)$. For a finite graph on points of $X$ containing the marks, the edges have two different quantities attached to them. The length of $vw$ is the given $d_X(v,w)$, whereas its capacity $\lambda_{vw}$ is freely chosen and nonnegative. We allow zero capacities and isolated vertices. Put
\[
 \mathcal E_X(G)=\sum_{vw\in E(G)}\lambda_{vw} d_X(v,w),\qquad
 H_G(\beta)=\sum_{T\in J}\beta_T h_G(T).
\]
Cut minima use capacities only. Edges are counted once. We first need a scalar minimization.

\begin{lemma}\label{lem:energy}
Among all placements $v\mapsto z_v\in B(\beta)$ of the graph vertices with the given values $z_{x_i}=c_i(\beta)$, the minimum of
$\sum_{vw}\lambda_{vw}\|z_v-z_w\|_1$ is $H_G(\beta)$.
\end{lemma}
\begin{proof}
A coordinate $T$ contributes
\[
 \int_0^{\beta_T}\ \sum_{vw}\lambda_{vw}
   \left|\one_{\{z_{v,T}>t\}}-\one_{\{z_{w,T}>t\}}\right|\,dt .
\]
For each edge the integrand without capacity is one on an interval of length $|z_{v,T}-z_{w,T}|$ and zero elsewhere up to endpoints. At every interior threshold the set of vertices above the threshold induces the required split at the terminals. The contribution is therefore at least $\beta_T h_G(T)$. Give value $\beta_T$ to the chosen side of a minimizing cut and zero elsewhere. This attains the bound. The coordinates may be chosen independently since the range is a product.
\end{proof}

\begin{theorem}[Host test]\label{th:host}
The prescription has an $L$-Lipschitz extension on $X$, for a finite $L\ge0$, if and only if
\begin{equation}\label{eq:host}
                  H_G(\beta)\le L\mathcal E_X(G)
\end{equation}
for every finite graph of the indicated kind. The optimal constant is attained.
\end{theorem}
\begin{proof}
An extension composed with the map into the target box gives placements of cost at most the right side, proving necessity.

For the converse first restrict to any finite subset $A$ containing the marks and let $E$ be all its unordered pairs of distinct points. For every eligible placement on $A$ let $r(z)$ be the vector of its image distances indexed by $E$. Consider the upper set
\[
      K=\{r(z)+u:z\text{ an eligible placement},\
                                u\in[0,\infty)^E\}.
\]
It is closed because the set of placements is compact and the map $r$ continuous. Indeed a convergent sequence of sums has a subsequence with convergent first summands, and the limiting difference belongs to the closed orthant. It is convex because a convex combination of placements is eligible and its distance vector is bounded componentwise by the same combination of their distance vectors.

Write $b_{vw}=Ld_X(v,w)$. If $b\notin K$, choose $a\in K$ of least Euclidean distance to $b$, possible by intersecting with a sufficiently large closed ball. Set $\lambda=a-b$. Minimality on each segment from $a$ to $q\in K$ gives
\[
           \langle\lambda,q-a\rangle\ge0
\]
by expanding the squared distance at the initial endpoint. Taking $q$ equal to $a$ plus a standard basis vector shows every $\lambda_e\ge0$. But then
\[
  \min_z\langle\lambda,r(z)\rangle
   \ \ge\ \langle\lambda,a\rangle
   \ =\ \langle\lambda,b\rangle+\|\lambda\|_2^2
   \ >\ \langle\lambda,b\rangle .
\]
The left side is $H_G(\beta)$ by Lemma~\ref{lem:energy} for the complete graph with these capacities. This contradicts \eqref{eq:host}. Thus $b\in K$ and there is a placement satisfying all distance bounds on $A$.

For arbitrary $X$, the compact product $B(\beta)^X$ has closed conditions for the marks and each pair bound. Every finite selection of conditions is satisfiable by the preceding argument, filling the other positions arbitrarily. Compactness gives a simultaneous solution. Compose with the map back into the target from Lemma~\ref{lem:box}. Finally, some finite constant always works. For instance let $\delta$ be the least intermark distance. Around each mark use a linear scalar bump $\max(0,1-2d_X(v,x_i)/\delta)$ multiplied by $y_i$, and sum these finitely many Lipschitz functions. This interpolates the data. The inequalities \eqref{eq:host} persist at the infimum of all feasible constants, proving attainment.
\end{proof}

The finite argument also works for constraints on just a specified edge set. One simply uses distance vectors indexed only by those edges. In particular for a graph with the path metric and positive lengths it is enough to test just that topology with all possible capacities, since satisfying the edge bounds implies satisfying the path bounds.

\subsection{When only the marked boxes matter}

\begin{corollary}\label{cor:allgraphs}
For two real $L^1$ spaces and $k$ prescribed values, the extension constant is at most $L$ if and only if
\begin{equation}\label{eq:allgraphs}
                 H_G(\beta)\le L H_G(\alpha)
\end{equation}
for every finite capacitated graph with $k$ terminals. For sufficiency it is enough to use the corner graph of $B(\alpha)$ with the marked corners as terminals.
\end{corollary}
\begin{proof}
For necessity pass to a map of the two boxes and take a placement of the vertices of an arbitrary graph in the input box attaining the minimum of Lemma~\ref{lem:energy} with masses $\alpha$. Its composition with the map gives an output placement of energy at most $L H_G(\alpha)$. Minimize on the output side.

For sufficiency, on the corner graph the original corner positions themselves give $H_G(\alpha)\le\mathcal E_{B(\alpha)}(G)$ by the lemma. Thus \eqref{eq:allgraphs} implies the edge version of the host test for that graph. Its solution is precisely a table \eqref{eq:table}, so Theorem~\ref{th:corners} supplies a global map.
\end{proof}

For four terminals this gives a second route to the real formula. By \eqref{eq:star}, it is enough to test the six edge vectors and the star. They evaluate the six distances and center cost of the marked boxes. Repeated inputs can either be left in the contraction proof of Theorem~\ref{th:real}, or identified before using the graph criterion. To see the latter reduction directly, duplicate a terminal by a new vertex joined to it with capacity greater than the total of all old capacities. Every split of positive mass keeps the duplicates together, so minimum cuts for these splits have their original values. Repeating this procedure shows that the tests with four labels imply all required tests after identification.

\section{A nine-point host with an extra constraint}\label{sec:nine}

We now compare the test with actual lengths in \eqref{eq:host} to the test using input cut minima in \eqref{eq:allgraphs}. The distinction already matters when all six pair ratios and the center ratio are one. The example also distinguishes the simultaneous extension problem from the problem of adding a single point at a time to the original marks.

Let $x_1,\ldots,x_4$ be the even words of $Q_3$ and let $c_i$ be the bitwise complement of $x_i$. Here $c_i$ denotes a vertex, without a mass argument. In the original cube $c_i$ is adjacent to the three $x_j$ with $j\ne i$. Add one vertex $z$ and join it to the four $c_i$ by edges of length $a\ge1$. All original edges have length one. Write $X_a$ for the nine vertices with the resulting path metric, and prescribe $x_i\mapsto x_i$ in real $\ell_1^3$.

\begin{theorem}\label{th:nine}
For every $a\ge1$ all seven ratios of \eqref{eq:real}, computed with the actual source cost, are one. The prescription extends nonexpansively to the four marks together with any one further vertex. The least constant on the whole of $X_a$ equals
\[
                         \max\left\{1,\frac{9}{2(3+a)}\right\}.
\]
In particular at $a=1$ it is $9/8$.
\end{theorem}
\begin{proof}
All distinct odd words have distance two. An excursion through $z$ between them has length $2a\ge2$, so no original cube distance changes. The distance from $z$ to each mark is $a+1$. In each coordinate there are two zeros and two ones among the marks. Thus at any cube vertex their total distance is six, whereas at $z$ it is $4(a+1)$. In the target the sum is six throughout $[0,1]^3$ and cannot decrease outside it by clipping. This proves the assertion about ratios. For one additional odd vertex use its own coordinates. For $z$ alone use $o=(1/2,1/2,1/2)$, at distance $3/2$ from every mark.

Let $F$ be any $L$-Lipschitz extension, clipped coordinatewise to the unit box. The distances from $F(c_i)$ to the three neighboring marks are each at most $L$, so
\[
 \|F(c_i)-x_i\|_1\ge 6-3L,\qquad
 \|F(z)-x_i\|_1\ge 6-(3+a)L.
\]
Sum the last inequality over the four marks. This gives $6\ge24-4(3+a)L$, which together with the pair bound gives the lower estimate.

Set $L$ equal to the displayed optimum, and put
\[
       t=\min(1,2aL/3),\qquad F(z)=o,\qquad F(c_i)=o+t(c_i-o).
\]
The new edges have image length $3t/2\le aL$. On an old edge the odd word and the mark agree in two positions and differ in one. Its image length is
\[
                      2\frac{1-t}{2}+\frac{1+t}{2}=\frac{3-t}{2}.
\]
If $t=1$ this equals one. Otherwise the bound $(3-t)/2\le L$ is equivalent to $(3+a)L\ge9/2$. All edges satisfy the required bound, which proves sufficiency.
\end{proof}

At $a=1$ each $F(c_i)$ has coordinates $1/8$ or $7/8$. The map contracts the four odd words toward the center while keeping the even words fixed. The ordinary inclusion of the eight cube vertices would leave no choice for $F(z)$ at this optimal constant. Indeed the four odd words themselves have minimum total distance six, so any point is at distance at least $3/2$ from some odd word.

\subsection{A certificate by terminal cuts}

Give every edge of the nine-vertex graph capacity one, retaining the lengths used to define $X_a$. The energy of the host positions is $12+4a$. Each target coordinate corresponds to a different balanced split. For any such split fix a side for $z$. Each $c_i$ has three incident terminal edges and one edge to $z$, and there are no edges among the $c_i$. For the two indices $i$ with $x_i$ on the side of $z$, the four neighbors of $c_i$ divide two and two. Its minimum contribution is two. For the other two indices the division is three and one, giving contribution one. Thus each balanced cut has value six, independently of the side chosen for $z$. The inequality \eqref{eq:host} gives
\[
                       18\le L(12+4a),
\]
exactly the extra bound found above. The host cannot be replaced by a real $L^1$ space while keeping the same extension problem for $1\le a<3/2$. More precisely, any isometric embedding of these nine vertices in such a space would have to lower the center cost of the four marks in the enlarged space to at most $6/L$, by restriction of the extension in Theorem~\ref{th:real}.

\section{A fixed metric in arbitrary ambient spaces}\label{sec:ambient}

For a metric $D$ on four labels define
\[
 M(D)=\max_{ij\mid kl\in\B}(D_{ij}+D_{kl}),\qquad
 S(D)=\min_i\sum_{j\ne i}D_{ij}.
\]
These are the maximum length of a perfect matching and the minimum length of a star with center at a label. For any ambient realization $x$ of $D$,
\[
 M(D)\le C(x)\le S(D)
\]
by using the triangle inequality and by testing the four marked centers.

The geometric construction uses the classical injective description of four-point metrics, as in \cite[Sec.~4]{Basso}. For background on injective spaces and the corresponding ball property see \cite{AP,Isbell}. We prove the needed properties here.

\begin{lemma}\label{lem:realizations}
Every value $T\in[M(D),S(D)]$ occurs as the cost of a realization of $D$ by marked corners of an $\ell_1$ box. At the value $M(D)$ the box contains an injective subspace containing the marks and a minimizing center.
\end{lemma}
\begin{proof}
Use the right sides of \eqref{eq:inverse} divided by two with $C=T$ as the masses. They are nonnegative. The formulas give a left inverse to the linear map from seven masses to six distances and cost, hence also a right inverse. This proves the realization assertion.

When $T=M(D)$ at least one balanced side vanishes. The other two balanced sides form a possibly degenerate rectangle $R$ in the sum metric. Orient all singletons as indicators. Start on the face where all singleton coordinates vanish and attach, at the rectangle corner corresponding to $i$, the segment along the $i$th singleton coordinate ending at $c_i$. Multiple segments may attach at the same point. The resulting subset $E$ has exactly the path metric of the indicated gluing by the sum formula. Every point of the rectangle minimizes the total distance, since singleton coordinates are zero and balanced coordinates have two marks at either end.

For clarity, injectivity means that a nonexpansive map into the space from any subset of any metric space extends nonexpansively to that metric space. It suffices that every family of closed balls with center distances at most the sums of the corresponding radii have a common point. To add a new domain point use balls about all existing images with radii the distances to the new point. A maximal extension exists by the union-of-chains argument and then has full domain.

The plane with the sum metric is isometric to the sup plane by $(u,v)\mapsto(u+v,u-v)$, which gives the ball property by intersecting intervals. The rectangle inherits the property by coordinate clipping in the sum metric. Attaching a segment at a point $a$ preserves it. Indeed if every ball contains $a$ there is nothing to show. Otherwise a ball missing $a$ lies on one side. Every ball centered on the other side reaches $a$, and restricts to a ball about $a$ on the chosen side with radius reduced by its center distance to $a$. The pairwise bounds persist by the additive distance through $a$. Apply the property on the chosen side. Induction proves injectivity of $E$.
\end{proof}

\begin{theorem}\label{th:absolute}
Fix $D$ and four targets $y_i$ in a real $L^1$ space. Among all metric spaces containing a labeled isometric copy of $D$, the largest possible least extension constant for these data equals
\begin{equation}\label{eq:absolute}
 \max\left\{\max_{i<j}\frac{D_{ij}(y)}{D_{ij}},\
                         \frac{C(y)}{M(D)}\right\}.
\end{equation}
The worst host can be chosen independently of the target. Consequently the sharp factor over nonexpansive prescriptions into all real $L^1$ spaces is $S(D)/M(D)$.
\end{theorem}
\begin{proof}
Map the marked subset of any host to the corresponding points of $E$ in Lemma~\ref{lem:realizations}. By injectivity the map extends nonexpansively. Include $E$ in its box and then apply Theorem~\ref{th:real} on the full ambient finite-dimensional $\ell_1$ of that box. Clipping to the box preserves the marks, hence the cost there is $M(D)$ also in the full space. This gives the upper bound in \eqref{eq:absolute}. In any fixed host the infimum over extensions is attained. By Lemma~\ref{lem:box} we can equivalently take the target to be the compact marked box. In its product indexed by the host, the closed sets imposing the prescription and Lipschitz bounds decreasing to the infimum are nested and nonempty, so have nonempty intersection by product compactness.

Conversely the space $E$ itself forces the pair ratios and the cost ratio by its minimizing center.

For a nonexpansive prescription, $C(y)\le S(D)$ by testing the target marked points. Equality is attained by a distance-preserving target realization with cost $S(D)$ from the lemma, viewed inside its full $\ell_1$ space.
\end{proof}

\begin{corollary}\label{cor:extreme}
The largest four-point extension factor into real $L^1$ spaces, even allowing all metric hosts, is $3/2$. A four-point metric achieves this worst factor precisely when it is equilateral. For a fixed list of four distinct points in a real $L^1$ host, the sharp factor over nonexpansive prescriptions into real $L^1$ spaces is $S(D)/C(x)$.
\end{corollary}
\begin{proof}
Let $W=\sum_{i<j}D_{ij}$. The mean star length is $W/2$ and the mean matching length is $W/3$. Thus $S/M\le 3/2$. Equality requires all stars to have equal length and all matchings to have equal length. In \eqref{eq:inverse} with cost $M$ this makes all balanced masses zero and all singleton masses equal. The metric is equilateral, and the converse follows by inspection. The fixed-host assertion follows from Theorem~\ref{th:real} and the same target of cost $S$ as in Theorem~\ref{th:absolute}. Example~\ref{ex:square} with the even words, interpreted in real spaces, realizes $3/2$ already with a real $\ell_1$ host.
\end{proof}

The formula distinguishes existence of a nonexpansive extension in \emph{every} host from existence in a chosen one. For example, if $S(D)=M(D)$ then every nonexpansive prescription to a real $L^1$ space extends in every host. When $S(D)>M(D)$ there is a single isometric prescription which extends in the realization of cost $S(D)$ but requires factor $S(D)/M(D)$ in the realization of cost $M(D)$.

\subsection{Metrics close to the worst factor}

The equality proof has a quantitative version. Normalize $M(D)=1$, which is harmless since simultaneous scaling of the distances leaves $S/M$ unchanged.

\begin{proposition}\label{prop:stability}
If $S(D)\ge 3/2-\eta$ with $\eta\ge0$, then
\[
       \tfrac12-\eta\ \le\ D_{ij}\ \le\ \tfrac12+\eta
                     \quad\text{for every }i\ne j .
\]
Conversely, if all distances lie between $1/2-\eta$ and $1/2+\eta$ under the same normalization, the factor is at least $3/2-3\eta$.
\end{proposition}
\begin{proof}
Take the realization of cost one from Lemma~\ref{lem:realizations}. Each singleton mass is $(s_i^*-1)/2\ge 1/4-\eta/2$. The distance between $i,j$ includes both singleton masses and only nonnegative further contributions. This gives the lower estimate. Applying it to the opposite pair and using $D_{ij}+D_{kl}\le1$ gives the upper estimate as well. For the converse sum the three lower estimates on each star.
\end{proof}

For $0<\eta<1/2$ set $D_{12}=1/2+\eta$, $D_{34}=1/2-\eta$ and all other distances equal to $1/2$. These are realized by the four arms of a star, two of length $1/4+\eta/2$ and two of length $1/4-\eta/2$. Every matching has length one and the shortest star at a label has length $3/2-\eta$. Thus the two bounds in the first assertion are sharp simultaneously.

There is also a direct interpretation of the difference between a given real $L^1$ host and the worst host. Set $T=C(x)$ and $M=M(D)$. From \eqref{eq:inverse} the smallest balanced mass in the box associated with $x$ is
\[
                          \min_B b_B=(T-M)/2.
\]
Decreasing all three balanced masses by the common amount $h\le\min b_B$, $h\ge0$, and adding $h$ to each singleton mass keeps the distances fixed and lowers the cost by $2h$. The four-label optimization over hosts stops exactly when one balanced mass vanishes. Dually, subtracting the smallest singleton mass from every singleton and adding it to every balanced mass gives the largest possible cost. In particular
\[
             S(D)-T=2\min_i a_i,\qquad
             S(D)-M(D)=2\bigl(\min_i a_i+\min_B b_B\bigr).
\]
These formulas explain the discrete even-step restriction of Proposition~\ref{prop:reconstruct} without requiring that every metric have an integral realization.

\section{Prescriptions of unbounded minimal size}

\subsection{Disjoint supports and feasibility of centers}

For the examples in this section the source is a star on its marked points and one additional point, lying inside a much larger space. The center condition extends from that star to the entire source. We give the metric argument and the integer version, the latter in relation to the star criterion of Hippel\"ainen \cite[Thm.~6.10]{Hipp}.

\begin{lemma}\label{lem:radial}
Suppose a metric space $X$ contains $o,x_1,\ldots,x_m$ with
\[
       d(o,x_i)=r_i>0,\qquad d(x_i,x_j)=r_i+r_j\quad(i\ne j).
\]
For targets $y_i$ in a real normed space $Y$, a map with these prescribed values and Lipschitz constant at most $L$ exists if and only if the balls of radii $Lr_i$ about $y_i$ have a common point. The same conclusion holds for a cube target when $X$ has integer distances and $L$ is a nonnegative integer.
\end{lemma}
\begin{proof}
The image of $o$ must be a common point. Conversely let $c$ be one and define
\[
                  h_i(v)=\max(0,r_i-d(v,x_i)).
\]
The positive sets are disjoint, since otherwise $d(x_i,x_j)<r_i+r_j$. Each $h_i$ is $1$-Lipschitz. In the real case, for $0\le u\le r_i$ take
\[
                  \gamma_i(u)=c+(u/r_i)(y_i-c).
\]
In the integer case take a shortest path from $c$ to $y_i$ and at integer $u$ use its vertex at distance $\min(Lu,d(c,y_i))$ from $c$. These maps start at $c$, end at $y_i$, and have Lipschitz constant at most $L$ in their respective parameters.

Use $\gamma_i(h_i(v))$ when $h_i(v)>0$ and $c$ elsewhere. The marks have the right images. When the set of indices active at either of the two points has size at most one, use the Lipschitz bounds on $\gamma_i$ and $h_i$. If $v,w$ are active at different indices $i,j$, the path through $v,w$ from $x_i$ to $x_j$ gives
\[
                     d(v,w)\ge h_i(v)+h_j(w).
\]
The distance of the two images via $c$ is at most $L$ times the right side, as required.
\end{proof}

\begin{proposition}\label{prop:stargrid}
Suppose the source marks are indicators of disjoint blocks of positive integral lengths $r_i$. Let the target words have $b_U$ columns of cut type $U$ after orientation and removal of constants. Define a polytope by the inequalities
\begin{equation}\label{eq:grid}
 0\le q_U\le b_U,\qquad
 \sum_{U:\,i\notin S_U}q_U+
 \sum_{U:\,i\in S_U}(b_U-q_U)\le r_i\qquad (1\le i\le m).
\end{equation}
The real $\ell_1$ prescription with these same coordinates admits a nonexpansive extension precisely when the polytope is nonempty. At a positive simultaneous repetition $h$ the Boolean prescription admits such an extension precisely when the polytope contains a point of $(h^{-1}\mathbb Z)^{\{U\}}$.
\end{proposition}
\begin{proof}
In the real case clip a candidate center into the unit box and pin constant columns to their common values. In a group of identical columns let $q_U$ be the sum of the center coordinates. Its contribution to the distance from word $i$ is $q_U$ or $b_U-q_U$ according to that word's common bit. Any value in $[0,b_U]$ is realizable, for instance by equal coordinates in a nonempty group. Lemma~\ref{lem:radial} gives the first assertion.

After $h$ repetitions a center word is specified for distance purposes by the integer number of ones in each group of $hb_U$ columns. Divide this number by $h$ to recover $q_U$, and divide the radius bounds by $h$ as well. Conversely every such choice of integers can be realized by using the first $hq_U$ positions in each group. Apply the integer assertion of the lemma.
\end{proof}

\begin{corollary}\label{cor:starrep}
If \eqref{eq:grid} is feasible over the reals, some positive repetition $h\le m^{m/2}$ admits a Boolean extension. Moreover, for some positive integer $g$ all feasible scales are multiples of $g$ and every sufficiently large multiple of $g$ is feasible.
\end{corollary}
\begin{proof}
Choose a vertex of the bounded polytope. Fix all variables at a bound to their integral values and let $j$ variables remain. There must be $j$ independent tight rows on these variables among the $m$ inequalities indexed by the labels. Otherwise a small displacement in either direction in their common kernel would exhibit a nontrivial segment through the vertex. If $j=0$ use $h=1$. Otherwise $j\le m$ and the system has integral right hand side and a square sign matrix. By Cramer's rule the absolute determinant clears all denominators. Its size is at most $j^{j/2}$, since orthogonalizing its rows does not increase their lengths and the absolute determinant is the product of the resulting lengths. Proposition~\ref{prop:stargrid} now applies.

Include zero temporarily in the set of feasible scales. This set is closed under addition by concatenating centers and adding their distance bounds. Let $a$ be its least positive member. The residues attained modulo $a$ form a subgroup, since a finite additively closed set containing zero contains the additive inverse of each member by taking repeated sums. Their inverse image in $\mathbb Z$ is $g\mathbb Z$ for a divisor $g$ of $a$, by division with remainder by the least positive member of this inverse image. Pick one feasible representative of each attained residue. Every multiple of $g$ at least as large as the maximum of those representatives is one of them plus a nonnegative multiple of $a$, as required.
\end{proof}

\subsection{Balanced columns give arbitrarily large obstructions}

\begin{theorem}\label{th:minimal}
For every even $m\ge4$ there are $m$ prescribed values between finite cubes such that every proper sublist extends nonexpansively while the whole list does not. This also holds between finite-dimensional real $\ell_1$ spaces, with optimal constant $(m-1)/(m-2)$ for the whole list.
\end{theorem}
\begin{proof}
Take one target coordinate for every balanced subset of the $m$ labels, and let $y_i$ be the membership vector of label $i$. Put
\[
 N=\binom m{m/2},\qquad D=2\binom{m-2}{m/2-1}=\frac{Nm}{2(m-1)},
 \qquad r=N-D.
\]
Every pair distance is $D$. The complement of $y_j$ is at distance $r$ from every other target. Take the source marks $x_i$ to be indicators of disjoint blocks of $r$ bits, so pair distances are $2r$ and each point is at distance $r$ from zero. Every possible image of zero has sum of distances to the targets at least $mN/2$, since every column is balanced. This applies also to arbitrary real output coordinates. Thus any extension has constant at least $N/(2r)=(m-1)/(m-2)>1$.

Omit label $j$ and take $c$ to be the complement of $y_j$. It is at distance $r$ from every remaining target. Lemma~\ref{lem:radial} gives both extensions with constant one. For the full real list take the all-halves vector as center. Its distance to every target is $N/2$, so the same lemma gives an extension with constant $N/(2r)$, as required.

\end{proof}

In particular no test requiring only that all sublists of a bounded size extend can characterize arbitrary prescriptions in either setting. The disjoint input blocks give a star configuration, closely related to the center feasibility problem for stars in \cite[Sec.~6]{Hipp}.

\subsection{A shorter family for powers of two}

For infinitely many $m$ there is no need for the binomial number of columns in the preceding construction. The elementary character table of a binary vector space gives an example in the smallest possible dimension for equidistant binary words.

\begin{proposition}\label{prop:short}
For $m=2^d$, $d\ge2$, the targets in Theorem~\ref{th:minimal} can be taken in $Q_{m-1}$ and the source blocks of length $m/2-1$. An equidistant list of $m$ distinct words in any binary cube requires at least $m-1$ coordinates.
\end{proposition}
\begin{proof}
Index rows by $u\in\mathbb F_2^d$ and columns by nonzero $v\in\mathbb F_2^d$. Put a one at $(u,v)$ when $\sum_j u_jv_j=1$ in the field. Each column is balanced, since translation of the row by a unit vector in a nonzero position of $v$ swaps its two levels. For distinct rows $u,u'$ their difference is nonzero. The same argument applied to the linear functional given by $u-u'$ shows that they differ in exactly $m/2$ positions, since the omitted zero column never contributes. Thus $N=m-1$, $D=m/2$ and $r=N-D=m/2-1$. Every step in the preceding proof uses only balance and these distances, and $N/(2r)=(m-1)/(m-2)$ still holds.

For the lower bound view the words $y_i$ as real vectors. Their squared Euclidean distances equal the common Hamming distance $D>0$. The Gram matrix of $y_i-y_m$ for $i<m$ has diagonal $D$ and off-diagonal $D/2$, by expanding each squared difference. Its quadratic form on coefficients $c_i$ is
\[
                  \frac{D}{2}\left(\sum_{i<m}c_i^2+
                                  \Big(\sum_{i<m}c_i\Big)^2\right).
\]
This is positive on every nonzero vector. Hence the $m-1$ differences are independent and the ambient dimension is at least $m-1$.
\end{proof}

The dimension statement concerns equidistant targets. The extension obstruction itself uses both the balance of the columns and the existence, after omitting any one row, of a center at distance $r$ from all remaining rows. An arbitrary equidistant configuration need not have these properties. For example, the ordinary unit vectors for $m>2$ have an unbalanced column at every position and a common center of radius one.

\section{Prescribed fixed sets in finite median graphs}\label{sec:fixed}

Requiring $F(s)=s$ for every $s$ of a set $S$ always permits the identity. Requiring that these be \emph{all} the fixed points changes the problem. Write $[a,b]$ for the interval of points $z$ satisfying $d(a,z)+d(z,b)=d(a,b)$. Two distinct members $a,b$ of $S$ are called neighbors in $S$ if their interval meets $S$ only at its endpoints. For the empty fixed set on any graph with an edge, interchange its endpoints and send every other vertex to one endpoint. This map is nonexpansive because its image has diameter one. A single vertex is always fixed on a one-vertex graph. Henceforth take $S$ nonempty.

\begin{theorem}\label{th:fix}
Let $S$ be a nonempty subset of a finite median graph $G$.
\begin{enumerate}
\item $S$ is the fixed set of a nonexpansive self-map of $G$ if and only if it is median closed and every interval between neighbors in $S$ is a cube.
\item $S$ is the common fixed set of a family of nonexpansive self-maps if and only if it is median closed and no interval between neighbors in $S$ has an internal vertex on every shortest path between its endpoints. In this case two nonexpansive retractions suffice.
\end{enumerate}
\end{theorem}

For $G$ a cube the interval condition in part 1 is automatic, recovering the classical majority-closed fixed sets \cite{FederBook,Gregor7}. For $G$ the product of a three-vertex path and an edge, take two opposite corners. The boundary paths have disjoint interiors, but the full six-vertex interval is not a cube. Thus the two assertions differ in this small graph. Feder's work on several maps \cite{Several} concerns finding common fixed points of given maps. Here we prescribe the entire common fixed set.

\subsection{A coordinate description}

Embed $G$ as in Proposition~\ref{prop:embed}. Complement coordinates so that $0\in S$. We use the binary constraint description of Section~\ref{sec:median}.

Suppose now that $S$ is median closed. Ignore coordinates pinned to zero on $S$ and group the others into blocks by equality of their columns on $S$. Write $A\preceq B$ if activating block $B$ forces $A$ on $S$. This is a partial order. Two distinct blocks conflict if they are never simultaneously active on $S$. Thus $S$ is precisely the collection of downsets of blocks with no conflicting pair. Every principal downset occurs, since it is contained in some member activating its greatest block.

Neighbors in $S$ differ on just one block. For incomparable downsets their intersection is strictly between them. For a strict inclusion one can add a minimal missing block from the larger downset. Conversely changing just one block leaves no intermediate member. Every block occurs as a difference, by removing the top of its principal downset.

For neighbors differing on $A$ all outside bits are fixed along the interval. Every pair pattern involving an outside bit and a bit in $A$ is then witnessed by an endpoint whenever the outside bit takes its prescribed value. Within $A$, both the empty and full sets occur, so the only constraints imposed by $G$ are implications. They define a partial order $P_A$ on its bits by the same connectedness argument as above. Applying the projection description of $G$, the interval is exactly the lattice of downsets of $P_A$. Its shortest paths from empty to full are linear extensions. It is a cube exactly when $P_A$ is an antichain, since its diameter is $|A|$ and otherwise some of the $2^{|A|}$ patterns are absent.

\subsection{One map or a family}

A nonexpansive map fixing $a,b$ sends their interval into itself and preserves distance to each endpoint there, by equality in the triangle inequality. Thus it fixes the median of any three fixed points. Also an internal point common to all shortest paths is alone at its distance level and must be fixed. These observations prove the common necessary conditions.

\begin{proof}[Sufficiency in Theorem~\ref{th:fix}, part 2]
For each block with more than one bit, choose two linear extensions with disjoint sets of nonempty proper initial downsets. To see existence, direct the interval edges by increasing cardinality. There is no internal vertex separating bottom from top by the hypothesis. The vertex form of Menger's theorem \cite{Menger} for directed paths gives two internally disjoint paths. Equivalently, split each internal vertex into an entrance and exit joined by a capacity-one arc, and give the other arcs capacity two. A cut of capacity below two would contradict the hypothesis, and two integral units of flow yield the paths. To see this directly, start with one path flow. If no residual path from bottom to top exists, the reachable set has all outgoing arcs saturated and all incoming arcs unused, giving a cut of capacity one. Otherwise augment by one unit and decompose the integral flow along the acyclic arcs. For a one-bit block use the same order twice.

For each of the two choices form a set of words by requiring the active bits in each block to be an initial segment of that order. A nonempty block requires every strictly lower block to be full. Conflicting blocks cannot both be nonempty. Restore the pinned zeros. The resulting set contains $S$ and is contained in $G$. Indeed within each block the order respects $P_A$. Across two different blocks every allowed bit pattern occurs on $S$, by the implications and conflicts used in defining the set. For example a one in $A$ and a zero in $B$ are allowed only if $B\not\preceq A$, in which case the principal downset of $A$ realizes that pair. Two ones are witnessed by nonconflict. Pair tests with a pinned bit are immediate.

All these requirements are binary constraints preserved by majority. The set is connected by repeatedly removing the last active bit from a maximal nonempty block. The retraction constructed above, restricted to $G$, fixes exactly this set. In their intersection each block is empty or full by disjointness of the two paths, so the intersection is $S$.
\end{proof}

\begin{proof}[Theorem~\ref{th:fix}, part 1]
Suppose $\Fix(F)=S$. On a neighbor interval the induced map on downsets preserves cardinality and inclusion. Indeed for nested downsets the distance is the difference of sizes, and downsets of those sizes at most that far apart must be nested in the same direction.

The singleton downsets, corresponding to minimal elements of $P_A$, map to singleton downsets. Choose a cycle of this finite function. The union of the singleton downsets in the cycle is fixed by inclusion preservation and cardinality. Since the only nonempty fixed downset in the interval is the full set, this cycle exhausts the block. Thus $P_A$ is an antichain. Inclusion and cardinality also force the action on all subsets to be the permutation induced by this single cycle.

Conversely, when all $P_A$ are antichains, allow arbitrary subsets within each block, keeping exactly the same cross-block constraints and pinned zeros as in the preceding proof. The resulting set $H$ is again a connected majority-closed subset of $G$ by the same pair and deletion arguments. Independently cycle all the bits of each block in one full cycle. Their product is an isometry of $H$ with fixed set $S$. Precompose it with a nonexpansive retraction of $G$ onto $H$.
\end{proof}

\subsection{Forced periodic points}

Suppose part 1 of Theorem~\ref{th:fix} holds. For each block $A$ put $m_A=|A|$.
Let $\mathcal P$ consist of assignments to blocks of states empty, full or partial, requiring a nonempty block to have all strictly lower blocks full and forbidding simultaneous nonempty conflicting blocks. Allow the partial state formally even at a one-bit block.

\begin{theorem}\label{th:period}
For each $k\ge1$ the minimum of $|\Fix(F^k)|$ among nonexpansive maps with $\Fix(F)=S$ is
\[
 \sum_{\sigma\in\mathcal P}
   \prod_{A:\,\sigma(A)=\mathrm{partial}}
         \bigl(2^{\gcd(m_A,k)}-2\bigr).
\]
One map attains the minima for all $k$. The least possible order of the permutation on periodic points is $\lcm_A m_A$, with empty least common multiple one. Equivalently this is the least common multiple of ambient distances between neighbors in $S$.
\end{theorem}
\begin{proof}
Take for each block just the interval below its principal downset, from the downset with the top removed to the full principal downset. These intervals together with $S$ generate $H$ under medians. Indeed they lie in $H$, which is majority closed. All permitted two-bit patterns within one block are witnessed by its chosen interval. Across blocks they occur already on $S$ by the argument in part 2. The projection characterization applied to the median closure gives the claim.

Any realizing $F$ acts on each chosen interval by one full cycle of its directions, and so agrees there and on $S$ with the associated product permutation on $H$. The periodic points of $F$ are closed under medians, by taking a common return power for three points. Moreover $F$ is an isometry on its periodic points, since the nonincreasing distances return to their original values. Hence it preserves their medians by uniqueness. It follows that all of $H$ is periodic and that $F$ agrees with the product permutation everywhere on $H$. In particular cycles chosen in different occurrences of the same block must agree.

The $k$th power of a full cycle on $m_A$ bits has $\gcd(m_A,k)$ orbits. A fixed subset is a union of orbits, with the empty and full choices removed for a partial block. This gives the stated count on $H$ and the lower bound for every map. Each interval forces period $m_A$ on its singleton level. The retraction followed by the product permutation has no periodic points off $H$ and has order $\lcm_A m_A$ on $H$. This proves both attainments.
\end{proof}

For a product of finite integer paths the cube condition has a simple interpretation. The interval is a product of paths, so two neighbors in $S$ must differ by at most one in each coordinate. Once this holds and $S$ is median closed, the period forced by such a pair is the number of coordinates in which it differs.

\subsection{Orbit counts and examples}

Let $B(k)$ denote the sum in Theorem~\ref{th:period}. Fixed-point counts include all shorter periods dividing $k$. Subtracting lower bounds in isolation need not give a lower bound on the difference. Here the invariant subset $H$ in the proof permits an exact count by period.

\begin{corollary}\label{cor:cycles}
Under the hypotheses of Theorem~\ref{th:period} the minimum number of distinct periodic orbits of exact length $r$ is
\[
              \frac1r\sum_{d\mid r}\mu(r/d)\,B(d),
\]
with simultaneous attainment for all $r$. Here $\mu(1)=1$, $\mu(n)=0$ if a prime square divides $n$, and otherwise $\mu(n)=(-1)^j$ for a product of $j$ distinct primes.
\end{corollary}
\begin{proof}
On $H$ every realizing map acts by a product of full cycles and has precisely $B(d)$ points fixed by its $d$th power. Write $P(e)$ for the number of points there with least period $e$. Then $B(d)=\sum_{e\mid d}P(e)$. In the asserted numerator the coefficient of $P(e)$ for $e\mid r$ is $\sum_{q\mid r/e}\mu(q)$. If $r/e>1$ the nonzero terms are indexed by subsets of its distinct prime divisors, with alternating signs, and cancel by toggling any one prime. If $e=r$ the sum is one. Thus the numerator is $P(r)$. Each orbit contributes $r$ points. Further orbits outside $H$ can only increase the count, and the realizing map of the theorem has none there.
\end{proof}

For a first example let $G=Q_5$ and take $S$ to consist of the words
\[
                         00000,\quad11000,\quad11111.
\]
There are two blocks, of sizes two and three, in that order. When the first block is partial the second must be empty. When the second is partial the first is full. Both blocks have unconstrained internal orders in the ambient cube, so one map suffices. The forced set is the union of a square and a three-cube with one common vertex. We obtain
\[
                B(k)=2^{\gcd(2,k)}+2^{\gcd(3,k)}-1 .
\]
Thus $B(1)=3$, $B(2)=5$, $B(3)=9$ and $B(6)=11$. The least possible order on the periodic points is six. The minimum orbit counts are three fixed points, one two-cycle, two three-cycles and no other cycles. In particular this order does not force even one orbit of length six.

For comparison, also permit the word $00111$ in $S$. Now the two blocks are independent. The forced set is the full cube and
\[
                    B(k)=2^{\gcd(2,k)+\gcd(3,k)} .
\]
In particular $B(1)=4$, $B(2)=8$, $B(3)=16$ and $B(6)=32$. The number of six-cycles is necessarily $(32-16-8+4)/6=2$. The order is unchanged. The difference comes from the possibility of two simultaneous partial blocks.

Finally consider explicitly the distinction between one and two maps in Theorem~\ref{th:fix}. Label the vertices of the three-by-two grid by $(i,j)$ with $0\le i\le2$, $0\le j\le1$ and take $S=\{(0,0),(2,1)\}$. The two paths given by increasing $i$ first or increasing $j$ first have only their endpoints in common. For each path, map a vertex to the point of that path at distance $i+j$ from the origin. These retractions are nonexpansive because the level function changes by one across an edge and consecutive path vertices are adjacent. Their common fixed set is $S$. A single map cannot realize it, since the full interval has diameter three but only six vertices. This gives an explicit pair of maps even without invoking the general retraction procedure.

\end{document}